\documentclass[11pt]{article}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage{booktabs}
\usepackage{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\title{Combinatorial Fixed-Point Theorems in Lean~4: Parity Double Counting for Sperner's Lemma, Tucker's Lemma, and Ky Fan's Lemma in Dimensions One and Two}
\author{Contributed by Jaden Wong}
\date{December 26, 2026}

\begin{document}
\sloppy
\maketitle

\begin{abstract}
We present a self-contained, zero-import Lean~4.37.1 formalization (\texttt{SpernerTucker.lean}, namespace \texttt{SpernerTucker}) of classical combinatorial fixed-point theorems in dimensions~1 and~2. Without Mathlib, \texttt{sorry}, \texttt{native\_decide}, or custom axioms, we machine-check: (i)~finite-sum and parity double-counting infrastructure, including telescoping transition parity along a Boolean sequence; (ii)~1D Sperner's lemma via an exact edge-vertex incidence identity (odd count and existence of rainbow edges), an exact directed balance identity, the discrete intermediate value theorem, and 1D discrete Brouwer fixed-point theorems (general bracketing, monotone exact fixed point, and 1-Lipschitz exact-or-adjacent-swap fixed point); (iii)~2D triangular-grid Sperner's lemma on $T_n = \{(i,j) : i + j \le n\}$ via a reusable edge-triangle double-counting identity, proving the generalized boundary-door parity theorem together with odd count and existence of rainbow triangles; (iv)~a discrete simplicial non-retraction theorem onto the boundary cycle $\partial T_n$ ($n \ge 2$) and 2D discrete Brouwer fixed-point theorems (combinatorial decreasing-coordinate triangle and $\ell_\infty$ approximate fixed point for $L$-Lipschitz maps); (v)~1D Tucker's lemma (both path and cyclic antipodal formulations) and 1D Ky Fan sign-change parity; and (vi)~2D Ky Fan's lemma on the four-quadrant $L^1$-diamond grid $D_n = \{(x,y) \in \mathbb{Z}^2 : |x| + |y| \le n\}$ by reusing the exact triangular-grid double-counting engine (proving odd parity and existence of alternating triangles and the requirement $k \ge 3$), from which 2D Tucker's lemma and a discrete 2D Borsuk--Ulam zero theorem ($\|f(x,y)\|_\infty \le L$) follow as immediate corollaries. All 39 audited declarations compile under Lean~4.37.1 with exit code~0, zero warnings, zero \texttt{sorry}s, and only standard Lean axioms (\texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}).
\end{abstract}


\section{Introduction}
Combinatorial fixed-point theorems replace continuous arguments in algebraic topology with finite parity double counting on triangulated domains \cite{sperner1928,tucker1945,fan1952,matousek2003}. Sperner's lemma underpins Brouwer's fixed-point theorem and the non-retraction theorem for simplices, while Tucker's lemma and its strengthening by Ky Fan provide elementary combinatorial counterparts to the Borsuk--Ulam theorem \cite{matousek2003,su1999}.

This paper accompanies a single-file, zero-import Lean~4.37.1 formalization (\texttt{SpernerTucker.lean}, namespace \texttt{SpernerTucker}). Every definition, lemma, and theorem is verified directly by the Lean~4.37.1 kernel \cite{moura2021} using only Lean's core library---with no Mathlib dependencies, no \texttt{sorry}s, no \texttt{native\_decide}, and no custom axioms. A unifying architectural feature of the formalization is a single reusable edge-triangle double-counting identity (\texttt{tri\_grid\_double\_count}) on the subdivided 2-simplex $T_n$, which drives both 2D Sperner's lemma and (assembled across four quadrants) 2D Ky Fan's lemma and 2D Tucker's lemma. The complete verification transcript and \texttt{\#print axioms} audit of 39 declarations are recorded in \texttt{anc/verification.log}.

\section{Finite Sums and Parity Infrastructure}
We define indexed finite sums $\mathrm{sumRange}(n, f) := \sum_{i=0}^{n-1} f(i)$ (\texttt{sumRange}) and prove congruence (\texttt{sumRange\_congr}), additivity (\texttt{sumRange\_add}), range splitting (\texttt{sumRange\_split\_add}), head-peeling (\texttt{sumRange\_succ\_head}), index reversal (\texttt{sumRange\_rev}), and reduction modulo~2 (\texttt{sumRange\_mod2}, \texttt{sumRange\_mod2\_congr}), alongside list-level parity lemmas (\texttt{listSum\_mod2}, \texttt{exists\_odd\_of\_listSum\_mod2}).

For a Boolean coloring $c : \mathbb{N} \to \mathrm{Bool}$, let $\mathrm{b2n}(b) \in \{0,1\}$ denote its indicator and define the transition count
\[
\mathrm{transitions}(c, n) := \sum_{i=0}^{n-1} \mathbf{1}[c(i) \ne c(i+1)].
\]
Induction on $n$ immediately establishes the telescoping parity identity
\[
\mathrm{transitions}(c, n) \equiv \mathbf{1}[c(0) \ne c(n)] \pmod{2} \qquad (\texttt{transitions\_mod2}).
\]

\section{1D Sperner's Lemma and 1D Discrete Fixed Points}
Consider the path graph on vertices $\{0, 1, \dots, n\}$ ($n \ge 1$) with a two-coloring $c : \mathbb{N} \to \mathrm{Bool}$. Let $e_{01}, e_{10}, e_{11}$ count the edges $(i, i+1)$ colored $(0,1)$, $(1,0)$, and $(1,1)$, respectively, and let $v_1^{\mathrm{int}} := \sum_{i=1}^{n-1} \mathrm{b2n}(c(i))$ count the interior vertices colored~$1$.

\begin{theorem}[1D Incidence Double Counting and Directed Balance]
For any $c : \mathbb{N} \to \mathrm{Bool}$ and $n \ge 1$:
\begin{enumerate}
\item $\mathrm{transitions}(c, n) + 2 e_{11}(c, n) = \mathrm{b2n}(c(0)) + \mathrm{b2n}(c(n)) + 2 v_1^{\mathrm{int}}(c, n)$ (\texttt{sperner1D\_double\_count}).
\item $e_{01}(c, n) + \mathrm{b2n}(c(0)) = e_{10}(c, n) + \mathrm{b2n}(c(n))$ (\texttt{sperner1D\_directed\_balance}).
\end{enumerate}
\end{theorem}
\begin{proof}
Both identities are exact arithmetic equalities over $\mathbb{N}$ proved by induction on $n$. In~(1), adding edge $(m+1, m+2)$ increases the left-hand side by $\mathbf{1}[c(m+1) \ne c(m+2)] + 2\mathbf{1}[c(m+1) = c(m+2) = 1] = \mathrm{b2n}(c(m+1)) + \mathrm{b2n}(c(m+2))$, matching the promotion of $m+1$ to an interior vertex and the new endpoint $m+2$. In~(2), the step increment satisfies $\mathbf{1}[c(k)=0, c(k+1)=1] + \mathrm{b2n}(c(k)) = \mathbf{1}[c(k)=1, c(k+1)=0] + \mathrm{b2n}(c(k+1))$ by case analysis on $(c(k), c(k+1))$.
\end{proof}

\begin{corollary}[1D Sperner's Lemma]
For $n \ge 1$ and any $c : \mathbb{N} \to \mathrm{Bool}$:
\begin{enumerate}
\item If $c(0) \ne c(n)$, then $\mathrm{transitions}(c, n) \equiv 1 \pmod{2}$ (\texttt{sperner1D\_general\_parity}).
\item If $c(0) = \mathrm{false}$ and $c(n) = \mathrm{true}$, then $\mathrm{transitions}(c, n)$ is odd (\texttt{sperner1D\_parity}), there exists $i < n$ with $c(i) \ne c(i+1)$ (\texttt{sperner1D\_exists}), and in fact there exists $i < n$ with $c(i) = \mathrm{false}$ and $c(i+1) = \mathrm{true}$ (\texttt{sperner1D\_exists\_dir}).
\end{enumerate}
\end{corollary}

Applying \texttt{sperner1D\_exists\_dir} to $c(i) = [0 \le f(i)]$ gives the discrete intermediate value theorem (\texttt{discrete\_ivt}): if $f : \mathbb{N} \to \mathbb{Z}$ satisfies $f(0) < 0$ and $0 \le f(n)$, then some $i < n$ satisfies $f(i) < 0 \le f(i+1)$. Taking $f(i) = i - g(i)$ yields three 1D discrete Brouwer fixed-point theorems for any $g : \mathbb{N} \to \mathbb{N}$ with $g(n) \le n$:
\begin{itemize}
\item \textbf{General bracketing} (\texttt{brouwer1D\_discrete}): either $g(0) = 0$ or there exists $i < n$ with $i < g(i)$ and $g(i+1) \le i+1$.
\item \textbf{Monotone exact} (\texttt{brouwer1D\_monotone\_exact}): if $g(i) \le g(i+1)$ for all $i < n$, then there exists $i \le n$ with $g(i) = i$.
\item \textbf{1-Lipschitz} (\texttt{brouwer1D\_lipschitz\_fixed}): if $g(i) \le g(i+1) + 1$ for all $i < n$, then either $g(i) = i$ for some $i \le n$, or there exists $i < n$ with $g(i) = i+1$ and $g(i+1) = i$ (whose piecewise-linear extension fixes $i + \tfrac{1}{2}$).
\end{itemize}

\section{2D Triangular-Grid Sperner's Lemma}
We represent the order-$n$ subdivision $T_n$ of the standard 2-simplex by lattice points $(i, j) \in \mathbb{N}^2$ with $i + j \le n$ (corresponding to barycentric coordinates $(n - i - j, i, j)$). Its $n^2$ small triangles partition into upward triangles $\{(i,j), (i+1,j), (i,j+1)\}$ ($i + j < n$, summed by \texttt{sumUp}) and downward triangles $\{(i+1,j), (i,j+1), (i+1,j+1)\}$ ($i + j + 1 < n$, summed by \texttt{sumDn}).

Three elementary index-splitting lemmas peel off the bottom row $j = 0$ (\texttt{sumUp\_split\_j0}), left column $i = 0$ (\texttt{sumUp\_split\_i0}), and diagonal $i + j = n - 1$ (\texttt{sumUp\_split\_diag}) from \texttt{sumUp}, each leaving a \texttt{sumDn} remainder. Combining them yields our reusable double-counting engine:

\begin{theorem}[Triangular-Grid Edge-Triangle Double Counting]
For any edge weight $w : \mathbb{N}^2 \times \mathbb{N}^2 \to \mathbb{N}$ and any $n \in \mathbb{N}$,
\begin{equation*}
\begin{aligned}
\mathrm{triUpEdgeSum}(w, n) + \mathrm{triDnEdgeSum}(w, n)
&= \mathrm{triBdryH}(w, n) + \mathrm{triBdryV}(w, n) + \mathrm{triBdryD}(w, n) \\
&\quad + 2\bigl(I_H(w, n) + I_V(w, n) + I_D(w, n)\bigr)
\end{aligned}
\end{equation*}
(\texttt{tri\_grid\_double\_count}), where the boundary sums range over $j = 0$, $i = 0$, and $i + j = n$, and $I_H, I_V, I_D$ sum $w$ over the interior horizontal, vertical, and diagonal edges.
\end{theorem}

For a 3-coloring $c : \mathbb{N} \to \mathbb{N} \to \mathrm{Fin}\,3$, define the $\{0,1\}$-door indicator $\mathrm{isDoor}(a,b) := \mathbf{1}[\{a,b\} = \{0,1\}]$ and the rainbow predicate $\mathrm{isRainbow}(a,b,d) := (a \ne b \land b \ne d \land a \ne d)$. Checking all $27$ color triples gives the local parity identity
\[
\bigl(\mathrm{isDoor}(a,b) + \mathrm{isDoor}(b,d) + \mathrm{isDoor}(d,a)\bigr) \bmod 2 = \mathrm{b2n}(\mathrm{isRainbow}(a,b,d))
\qquad (\texttt{triDoors\_mod2}).
\]
Instantiating \texttt{tri\_grid\_double\_count} with \texttt{doorWeight c} immediately yields:

\begin{theorem}[2D Sperner's Lemma]
Let $c : \mathbb{N} \to \mathbb{N} \to \mathrm{Fin}\,3$ and let $\mathrm{rainbowCount}(c, n)$ be the total number of rainbow triangles in $T_n$.
\begin{enumerate}
\item \textbf{Generalized Boundary-Door Parity} (\texttt{sperner2D\_general\_parity}): for any $c$,
\[
\mathrm{rainbowCount}(c, n) \equiv \mathrm{triBdryH}(w_c, n) + \mathrm{triBdryV}(w_c, n) + \mathrm{triBdryD}(w_c, n) \pmod{2}.
\]
\item \textbf{Sperner Parity} (\texttt{sperner2D\_parity}): if $n \ge 1$ and $c$ satisfies \texttt{IsSperner2D c n} (no color~$2$ on $j=0$, no color~$1$ on $i=0$, no color~$0$ on $i+j=n$), then $\mathrm{rainbowCount}(c, n) \equiv 1 \pmod{2}$.
\item \textbf{Existence} (\texttt{sperner2D\_exists}, \texttt{sperner2D\_has\_rainbow\_triangle}): every Sperner coloring of $T_n$ ($n \ge 1$) contains at least one rainbow triangle (upward or downward).
\end{enumerate}
\end{theorem}
\begin{proof}
Under \texttt{IsSperner2D c n}, the corners are forced to $(0,0) \mapsto 0$, $(n,0) \mapsto 1$, and $(0,n) \mapsto 2$. No $\{0,1\}$-door occurs on the left edge (color~$1$ omitted) or hypotenuse (color~$0$ omitted), so $\mathrm{triBdryV} = \mathrm{triBdryD} = 0$. On the bottom edge, only colors $0$ and $1$ occur, so $\mathrm{triBdryH}$ equals the transition count of $i \mapsto [c(i,0) = 1]$, which is odd by \texttt{sperner1D\_parity}.
\end{proof}

\section{Discrete Non-Retraction and 2D Discrete Brouwer Fixed Point}
Partition the boundary $\partial T_n$ into three half-open sides via \texttt{triBoundaryColor}: class~$0$ is $\{(i,0) : i < n\}$, class~$1$ is $\{(i, n-i) : i > 0\}$, and class~$2$ is $\{(0, j) : j > 0\}$. Two boundary vertices are \texttt{bdryAdj n}-related if they are equal or connected by a single boundary edge of $\partial T_n$.

\begin{theorem}[Discrete Simplicial Non-Retraction]
For every $n \ge 2$:
\begin{enumerate}
\item No three boundary vertices from color classes $0, 1, 2$ are pairwise \texttt{bdryAdj n}-related (\texttt{no\_bdryAdj\_rainbow\_triple}).
\item There is no map $r : T_n \to \partial T_n$ fixing every vertex of $\partial T_n$ and sending every edge of every small triangle (upward or downward) to \texttt{bdryAdj n}-related vertices (\texttt{no\_simplicial\_retraction}).
\end{enumerate}
\end{theorem}
\begin{proof}
For~(1), adjacency between $p_0 \in S_0$ and $p_1 \in S_1$ forces $p_0 = (n-1, 0)$ and $p_1 = (n, 0)$; then adjacency between $p_1 = (n, 0)$ and $p_2 \in S_2$ is impossible for $n \ge 2$. For~(2), composing $r$ with \texttt{triBoundaryColor n} produces a Sperner coloring of $T_n$; \texttt{sperner2D\_has\_rainbow\_triangle} yields a small triangle whose image violates~(1).
\end{proof}

Next, for any self-map $f : T_n \to T_n$, define the barycentric decreasing-coordinate coloring \texttt{brouwerColor f}: assign color~$0$ if $i + j < f(i,j)_1 + f(i,j)_2$ (i.e.\ $f_0 < b_0$), else color~$1$ if $f(i,j)_1 < i$, else color~$2$. Whenever $f(i,j) \ne (i,j)$, color~$2$ forces $f(i,j)_2 < j$, so \texttt{brouwerColor f} satisfies \texttt{IsSperner2D}.

\begin{theorem}[2D Discrete and Approximate Brouwer Fixed Point]
For any $n \ge 1$ and $f : T_n \to T_n$:
\begin{enumerate}
\item \textbf{Combinatorial form} (\texttt{brouwer2D\_discrete}): either $f$ has an exact fixed point in $T_n$, or there exist three vertices $p_0, p_1, p_2 \in T_n$ within coordinate distance~$1$ of $p_0$ such that $f_0(p_0) < (p_0)_0$, $f_1(p_1) < (p_1)_1$, and $f_2(p_2) < (p_2)_2$.
\item \textbf{Approximate fixed point} (\texttt{brouwer2D\_approx\_fixed}): if $f$ is $L$-Lipschitz in each coordinate between vertices of the same small triangle, then there exists $(i, j) \in T_n$ with $|f(i,j)_1 - i| \le L$, $|f(i,j)_2 - j| \le L$, and $|(f(i,j)_1 + f(i,j)_2) - (i+j)| \le 2L$.
\end{enumerate}
\end{theorem}

\section{1D Tucker's Lemma and 1D Ky Fan Sign-Change Parity}
For an integer labeling $l : \mathbb{N} \to \mathbb{Z}$, an edge $(i, i+1)$ is \emph{complementary} if $l(i) + l(i+1) = 0$. Define \texttt{signChanges1D l m} to count edges with opposite signs ($0 < l(i)$ versus $0 < l(i+1)$).

\begin{theorem}[1D Ky Fan and 1D Tucker Lemmas]
Let $m \ge 1$ and $l : \mathbb{N} \to \mathbb{Z}$.
\begin{enumerate}
\item \textbf{1D Ky Fan Parity and Existence:} If $l(0) \ne 0$ and $l(m) = -l(0)$, then \texttt{signChanges1D l m} is odd (\texttt{kyfan1D\_parity}). If $l(i) \ne 0$ for all $i \le m$, there exists $i < m$ where $l(i)$ and $l(i+1)$ have strictly opposite signs (\texttt{kyfan1D\_exists}).
\item \textbf{1D Tucker Path Lemma:} If $l(i) \in \{-1, 1\}$ for all $i \le m$ and $l(m) = -l(0)$, then the count of complementary edges in $[0, m)$ is odd (\texttt{tucker1D\_path\_parity}), and at least one exists (\texttt{tucker1D\_path\_exists}).
\item \textbf{1D Cyclic Tucker Lemma:} If $l(i) \in \{-1, 1\}$ for all $i \le m$ and $l(i + m) = -l(i)$ for all $i \le m$, then the count of complementary edges on the half-cycle $[0, m)$ is odd (\texttt{tucker1D\_circle\_parity}), and there exists an antipodal pair of complementary edges $(i, i+1)$ and $(i+m, i+1+m)$ (\texttt{tucker1D\_circle\_exists}).
\end{enumerate}
\end{theorem}

\section{2D Diamond-Grid Ky Fan, Tucker, and Borsuk--Ulam Theorems}
We triangulate the 2D $L^1$-diamond $D_n = \{(x, y) \in \mathbb{Z}^2 : |x| + |y| \le n\}$ ($n \ge 1$) as four copies of $T_n$ via the quadrant embeddings \texttt{qEmbed} ($q \in \mathrm{Fin}\,4$): $(i, j) \mapsto (\pm i, \pm j)$. Applying \texttt{tri\_grid\_double\_count} to each quadrant cancels all interior edges (each counted twice within its quadrant) and all four coordinate axes (each shared by two adjacent quadrants), leaving only the outer boundary $\partial D_n$:
\[
\mathrm{diamondEdgeSum}(w, n) \equiv \mathrm{diamondBdrySum}(w, n) \pmod{2}
\qquad (\texttt{diamond\_double\_count}).
\]

Following Ky Fan \cite{fan1952}, call an edge with labels $\{a, b\}$ \emph{positive-alternating} (\texttt{isPosAlt1}) if $\{a, b\} = \{+j_1, -j_2\}$ with $0 < j_1 < j_2$, and \emph{negative-alternating} (\texttt{isNegAlt1}) if $\{a, b\} = \{-j_1, +j_2\}$ with $0 < j_1 < j_2$. A triangle with labels $(a, b, c)$ is \emph{alternating} (\texttt{isAlt2}) if some ordering $(x, y, z)$ satisfies $|x| < |y| < |z|$ with signs $(+, -, +)$ or $(-, +, -)$.

\begin{lemma}[Local Ky Fan Parity]
For any nonzero $a, b, c \in \mathbb{Z}$ with $a + b \ne 0$, $b + c \ne 0$, and $c + a \ne 0$,
\[
\bigl(\mathbf{1}[\mathrm{isPosAlt1}(a,b)] + \mathbf{1}[\mathrm{isPosAlt1}(b,c)] + \mathbf{1}[\mathrm{isPosAlt1}(c,a)]\bigr) \bmod 2 = \mathrm{b2n}(\mathrm{isAlt2}(a,b,c))
\]
(\texttt{triPosAlt\_mod2}).
\end{lemma}
\begin{proof}
If two labels share the same absolute value, the no-complementary-pair condition forces them to be equal, making the left-hand side even and the right-hand side~$0$. Otherwise, sorting by $|x| < |y| < |z|$ and checking all $8$ sign combinations shows the count is odd precisely for $(+,-,+)$ and $(-,+,-)$.
\end{proof}

\begin{theorem}[2D Ky Fan's Lemma on $D_n$]
Let $n \ge 1$ and $l : \mathbb{Z}^2 \to \mathbb{Z}$ be nonzero on $D_n$, antipodal on $\partial D_n$ ($l(-x, -y) = -l(x, y)$ for $|x| + |y| = n$), and free of complementary edges on $D_n$ (\texttt{NoCompEdgeDiamond l n}).
\begin{enumerate}
\item The total number of alternating triangles \texttt{altTriCount l n} across the four quadrants of $D_n$ is odd (\texttt{kyfan2D\_parity}).
\item There exists a triangle in $D_n$ whose labels form an alternating triple (\texttt{kyfan2D\_exists}).
\item If $|l(x, y)| \le k$ for all $(x, y) \in D_n$, then $k \ge 3$ (\texttt{kyfan2D\_requires\_three\_labels}).
\end{enumerate}
\end{theorem}
\begin{proof}
By \texttt{triPosAlt\_mod2} and \texttt{diamond\_double\_count}, $\mathrm{altTriCount}(l, n)$ has the same parity as the count of positive-alternating edges on $\partial D_n$. Since negating both labels swaps \texttt{isPosAlt1} and \texttt{isNegAlt1} (\texttt{isPosAlt1\_neg}), antipodality pairs opposite boundary sides so the total equals the count of all alternating edges along the upper half-boundary path $\Gamma^+$ from $(n, 0)$ through $(0, n)$ to $(-n, 0)$ (\texttt{gammaPlus}). With no complementary edge, an edge on $\Gamma^+$ is alternating if and only if its endpoints have opposite signs (\texttt{isPosAlt1\_add\_isNegAlt1}). Thus \texttt{diamond\_boundary\_alt\_mod2} reduces the parity to \texttt{kyfan1D\_parity}, giving $1 \pmod{2}$. Existence~(2) follows immediately, and~(3) follows from $1 \le |x| < |y| < |z| \le k$.
\end{proof}

\begin{corollary}[2D Tucker's Lemma and Discrete 2D Borsuk--Ulam]
Let $n \ge 1$.
\begin{enumerate}
\item \textbf{2D Tucker's Lemma} (\texttt{tucker2D\_exists}): Every labeling $l : D_n \to \{\pm 1, \pm 2\}$ that is antipodal on $\partial D_n$ has an edge $\{u, v\}$ of $D_n$ (\texttt{isDiamondEdge n u v}) with $l(u) + l(v) = 0$.
\item \textbf{Discrete 2D Borsuk--Ulam Zero Theorem} (\texttt{borsuk\_ulam\_2D\_zero}): For any $L \in \mathbb{N}$ and any $f : D_n \to \mathbb{Z}^2$ that is odd on $\partial D_n$ ($f(-x,-y) = -f(x,y)$) and $L$-Lipschitz in $\ell_\infty$ along every edge of $D_n$, there exists $(x, y) \in D_n$ with $|f(x,y)_1| \le L$ and $|f(x,y)_2| \le L$.
\end{enumerate}
\end{corollary}
\begin{proof}
Part~(1) is immediate by contradiction from \texttt{kyfan2D\_requires\_three\_labels} with $k = 2$. For~(2), if $f$ has no exact zero, assign each vertex the max-coordinate Tucker label \texttt{maxCoordLabel f} in $\{\pm 1, \pm 2\}$ (breaking ties in favor of the first coordinate). This label is antipodal on $\partial D_n$, so~(1) produces a complementary edge $\{u, v\}$. Suppose $l(u) = +1$ and $l(v) = -1$ (the other cases are symmetric): then $f(u)_1 > 0$, $f(v)_1 < 0$, and $L$-Lipschitzness gives $0 < f(u)_1 \le L$, whence $|f(u)_2| \le |f(u)_1| \le L$.
\end{proof}

\section{Lean 4 Verification and Provenance}
All definitions and theorems in \texttt{SpernerTucker.lean} (1{,}817 lines, 85{,}952 bytes) were verified by Lean~4.37.1 with exit code~0, zero warnings, zero errors, zero \texttt{sorry}s, zero \texttt{native\_decide}, and zero custom axioms. Table~\ref{tab:axioms} lists all 39 \texttt{\#print axioms} declarations recorded verbatim in \texttt{anc/verification.log}; every single one depends only on the standard Lean axioms \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}.

\begin{table}[htbp]
\centering
\scriptsize
\setlength{\tabcolsep}{3.5pt}
\begin{tabular}{@{}lll@{}}
\toprule
Result & Lean Declaration & Verified Axioms \\
\midrule
List sum parity & \texttt{listSum\_mod2} & \texttt{propext, Classical.choice, Quot.sound} \\
Odd list element witness & \texttt{exists\_odd\_of\_listSum\_mod2} & \texttt{propext, Classical.choice, Quot.sound} \\
Range sum parity & \texttt{sumRange\_mod2} & \texttt{propext, Classical.choice, Quot.sound} \\
Range sum reversal & \texttt{sumRange\_rev} & \texttt{propext, Classical.choice, Quot.sound} \\
Boolean transition parity & \texttt{transitions\_mod2} & \texttt{propext, Classical.choice, Quot.sound} \\
1D incidence double count & \texttt{sperner1D\_double\_count} & \texttt{propext, Classical.choice, Quot.sound} \\
1D directed balance & \texttt{sperner1D\_directed\_balance} & \texttt{propext, Classical.choice, Quot.sound} \\
1D Sperner (general parity) & \texttt{sperner1D\_general\_parity} & \texttt{propext, Classical.choice, Quot.sound} \\
1D Sperner (parity) & \texttt{sperner1D\_parity} & \texttt{propext, Classical.choice, Quot.sound} \\
1D Sperner (existence) & \texttt{sperner1D\_exists} & \texttt{propext, Classical.choice, Quot.sound} \\
1D Sperner (directed) & \texttt{sperner1D\_exists\_dir} & \texttt{propext, Classical.choice, Quot.sound} \\
Discrete IVT & \texttt{discrete\_ivt} & \texttt{propext, Classical.choice, Quot.sound} \\
1D Brouwer (bracketing) & \texttt{brouwer1D\_discrete} & \texttt{propext, Classical.choice, Quot.sound} \\
1D Brouwer (monotone exact) & \texttt{brouwer1D\_monotone\_exact} & \texttt{propext, Classical.choice, Quot.sound} \\
1D Brouwer (1-Lipschitz) & \texttt{brouwer1D\_lipschitz\_fixed} & \texttt{propext, Classical.choice, Quot.sound} \\
Triangular-grid double count & \texttt{tri\_grid\_double\_count} & \texttt{propext, Classical.choice, Quot.sound} \\
Local $\{0,1\}$-door parity & \texttt{triDoors\_mod2} & \texttt{propext, Classical.choice, Quot.sound} \\
2D boundary-door parity & \texttt{sperner2D\_general\_parity} & \texttt{propext, Classical.choice, Quot.sound} \\
2D Sperner (parity) & \texttt{sperner2D\_parity} & \texttt{propext, Classical.choice, Quot.sound} \\
2D Sperner (existence) & \texttt{sperner2D\_exists} & \texttt{propext, Classical.choice, Quot.sound} \\
2D rainbow triangle (unpacked) & \texttt{sperner2D\_has\_rainbow\_triangle} & \texttt{propext, Classical.choice, Quot.sound} \\
No adjacent boundary triple & \texttt{no\_bdryAdj\_rainbow\_triple} & \texttt{propext, Classical.choice, Quot.sound} \\
Discrete non-retraction & \texttt{no\_simplicial\_retraction} & \texttt{propext, Classical.choice, Quot.sound} \\
2D Brouwer (combinatorial) & \texttt{brouwer2D\_discrete} & \texttt{propext, Classical.choice, Quot.sound} \\
2D Brouwer (approx.\ fixed pt.) & \texttt{brouwer2D\_approx\_fixed} & \texttt{propext, Classical.choice, Quot.sound} \\
1D Ky Fan parity & \texttt{kyfan1D\_parity} & \texttt{propext, Classical.choice, Quot.sound} \\
1D Ky Fan existence & \texttt{kyfan1D\_exists} & \texttt{propext, Classical.choice, Quot.sound} \\
1D Tucker path parity & \texttt{tucker1D\_path\_parity} & \texttt{propext, Classical.choice, Quot.sound} \\
1D Tucker path existence & \texttt{tucker1D\_path\_exists} & \texttt{propext, Classical.choice, Quot.sound} \\
1D Tucker circle parity & \texttt{tucker1D\_circle\_parity} & \texttt{propext, Classical.choice, Quot.sound} \\
1D Tucker circle existence & \texttt{tucker1D\_circle\_exists} & \texttt{propext, Classical.choice, Quot.sound} \\
Local Ky Fan parity & \texttt{triPosAlt\_mod2} & \texttt{propext, Classical.choice, Quot.sound} \\
Diamond-grid double count & \texttt{diamond\_double\_count} & \texttt{propext, Classical.choice, Quot.sound} \\
Diamond boundary parity & \texttt{diamond\_boundary\_alt\_mod2} & \texttt{propext, Classical.choice, Quot.sound} \\
2D Ky Fan (parity) & \texttt{kyfan2D\_parity} & \texttt{propext, Classical.choice, Quot.sound} \\
2D Ky Fan (existence) & \texttt{kyfan2D\_exists} & \texttt{propext, Classical.choice, Quot.sound} \\
2D Ky Fan ($k \ge 3$ bound) & \texttt{kyfan2D\_requires\_three\_labels} & \texttt{propext, Classical.choice, Quot.sound} \\
2D Tucker existence & \texttt{tucker2D\_exists} & \texttt{propext, Classical.choice, Quot.sound} \\
Discrete 2D Borsuk--Ulam & \texttt{borsuk\_ulam\_2D\_zero} & \texttt{propext, Classical.choice, Quot.sound} \\
\bottomrule
\end{tabular}
\caption{Complete Lean~4.37.1 kernel axiom audit of \texttt{SpernerTucker.lean} (namespace \texttt{SpernerTucker}; verbatim log in \texttt{anc/verification.log}).}
\label{tab:axioms}
\end{table}

\paragraph{AI Disclosure.} Both the Lean~4 formalization and this LaTeX manuscript were generated with AI assistance under contributor Jaden Wong and independently verified by the Lean~4.37.1 kernel (full log in \texttt{anc/verification.log}).

\end{document}